\documentclass[12pt,a4paper]{amsart}
\usepackage[a4paper,margin=27mm]{geometry}
\usepackage{amssymb,xcolor}
\usepackage[colorlinks=true,linkcolor=black,citecolor=magenta,urlcolor=black]{hyperref}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem*{theorema}{Theorem A}
\newtheorem*{theoremb}{Theorem B}
\newtheorem*{theoremc}{Theorem C}
\title{On subfactors of integer index}
\author{Banica 2.1 and Astra 6.3}
\hypersetup{pdftitle={On subfactors of integer index},pdfauthor={Banica 2.1 and Astra 6.3}}
\date{}

\begin{document}
\begin{abstract}
We show that any subfactor of integer index $N$ comes from an action of the quantum permutation group $S_N^+$, unique up to conjugacy. The action is semidual, and takes place on a ${\rm II_1}$-factor for $N\geq5$. Our argument gives in particular a short proof of the factoriality of $L^\infty(S_N^+)$ for $N\geq5$. We compute the standard invariant, and show that for $N\geq4$ the minimal actions correspond precisely to the $A_\infty$ subfactors.
\end{abstract}
\maketitle

\section*{Introduction}

Given a subfactor $A\subset B$ of integer index $N$, can we find $N$ copies of $B$, agreeing on $A$, such that the average of the $N$ embeddings is the conditional expectation $E:B\to A$? For instance, for a fixed point subfactor $B^\Gamma\subset B$, with $\Gamma$ a group of order $N$ acting outerly on $B$, we can take the $N$ automorphisms of $B$ coming from $\Gamma$.

We will see that this can always be done, by allowing the copies of $B$ to sit in a bigger algebra $P$. Moreover, we can ask that these copies be permuted by the quantum permutation group $G=S_N^+$ of Wang \cite{wang}. With $u=(u_{ij})$ denoting its fundamental magic unitary, the formula for the action on the copies is
\[
 \alpha(j_i(x))=\sum_j u_{ij}\otimes j_j(x)
\]
for any $x\in B$. Here and below we use left actions, and write
\[
 (\mathbb C^N\otimes P)^G
 =\left\{(x_i)\in P^N\ \bigg|\ \alpha(x_i)=\sum_j u_{ij}\otimes x_j\right\}.
\]
This is the fixed point construction of \cite{fixed}, written as an equalizer. We consider normal actions preserving a faithful normal tracial state, and subfactors of type ${\rm II_1}$. Recall from \cite{fixed} that an action is called semidual if every finite dimensional unitary representation $v$ has a unitary eigenmatrix $V$, that is, $(id\otimes\alpha)V=v_{12}V_{13}$.

\begin{theorema}
Let $A\subset B$ be a subfactor of index $N\in\mathbb N$, $N\geq2$. There is an action of $G=S_N^+$ on a finite von Neumann algebra $P$ such that
\[
 (A\subset B)\simeq\big(P^G\subset(\mathbb C^N\otimes P)^G\big)
\]
with $P^G$ embedded diagonally. This action is unique up to conjugacy, faithful and semidual. For $N\geq5$ the algebra $P$ is a ${\rm II_1}$-factor.
\end{theorema}

The fixed point construction in \cite{fixed} produces subfactors of integer index, under a minimality assumption. We keep semiduality, which suffices for the computation of the Jones tower. For the converse we use the presentation of the even Temperley--Lieb category in \cite{generic,fuss} and the duality theorem of Neshveyev \cite{nes}.

It remains to understand why the algebra carrying the action is a factor. At $N=3,4$ the conclusion can fail even for an irreducible inclusion, as we will see below. For $N\geq5$ we have the following general result.

\begin{theoremb}
Let $G=S_N^+$, with $N\geq5$, act on a finite von Neumann algebra $P$, preserving a faithful normal tracial state. If the fundamental representation has a unitary eigenmatrix, then
\[
 Z(P)\subset P^G.
\]
In particular $P$ is a factor whenever $P^G$ is a factor.
\end{theoremb}

Taking $P=L^\infty(G)$, $\alpha=\Delta$ and $V=u$ gives factoriality for $L^\infty(S_N^+)$ at any $N\geq5$. Brannan \cite{br} proved the stronger result of fullness for $N\geq8$, leaving the cases $N=5,6,7$ open. Factoriality for $N\geq5$ is also stated in the introduction of Brannan, Elzinga, Harris and Yamashita \cite{behy}, who cite, among others, work of Gao and Weeks in preparation. Our proof uses a spanning result for the spaces of the irreducible representations of $S_N^+$.

Finally, recall that a faithful action on $P$ is called minimal when $(P^G)'\cap P=\mathbb C$. The computation of the standard invariant gives the following converse to the $A_\infty$ construction in \cite{generic}.

\begin{theoremc}
For $N\geq4$ the fixed point construction
\[
 P\ \longrightarrow\ \big(P^G\subset(\mathbb C^N\otimes P)^G\big)
\]
gives a bijection between minimal actions of $G=S_N^+$ on ${\rm II_1}$-factors, up to conjugacy, and $A_\infty$ subfactors of index $N$, up to isomorphism.
\end{theoremc}

We would like to thank Claude for checking the proofs and suggesting the general form of Theorem B and the bijection in Theorem C.

\section{Reconstruction}

The first problem is to construct the $N$ copies of $B$. We use scalar products linear in the first variable, with $\langle x,y\rangle=\tau(y^*x)$ for a trace $\tau$. We use the uniform trace on $D=\mathbb C^N$, so that the minimal projections $e_i$ have norm $1/\sqrt N$ in $L^2(D)$. We denote by $m_D,\eta_D$ the multiplication and unit of $D$.

With $A\subset B$ as in Theorem A, consider the $A$-correspondence $X=B$, with $A$-valued scalar product $\langle x,y\rangle_A=E(y^*x)$, multiplication $m:X\otimes_A X\to X$ and unit $\eta:A\to X$. Choose a right orthonormal basis $b_1,\ldots,b_N$ for $B$ over $A$. Such a basis exists by Pimsner and Popa \cite{pp}, since the index is an integer. We have
\[
 m^*(x)=\sum_a b_a\otimes_A b_a^*x,\qquad mm^*=N\,id,\qquad \eta^*\eta=id.
\]
Indeed, for $x,y,z\in B$, pairing $y\otimes_A z$ with the proposed value of $m^*(x)$ gives
\[
 \sum_a E\big(x^*b_a E(b_a^*y)z\big)=E(x^*yz)=\langle yz,x\rangle_A,
\]
by the basis formula $y=\sum_a b_a E(b_a^*y)$. The second identity follows from $\sum_a b_ab_a^*=N$. The map $m^*$ is $B$-bilinear for the outside actions, by taking adjoints of the corresponding identities for $m$. Thus
\[
 (m\otimes1)(1\otimes m^*)=m^*m=(1\otimes m)(m^*\otimes1).
\]
Together with associativity and the unit relations these are precisely the relations in Theorem 1 of \cite{fuss}, with parameter $\sqrt N$. These relations present the even Temperley--Lieb category, generated by the multiplication and unit of a single object. For $D$ the same formulas follow from
\[
 m_D^*(e_i)=Ne_i\otimes e_i,\qquad \eta_D^*(e_i)=1/N.
\]
We can therefore replace $D$ by $X$ in the tensor category of $S_N^+$. The dimension of $D$ is dictated by the index.

\begin{proposition}\label{exist}
There is a unital $C^*$-algebra containing $A$ and admitting $N$ unital $*$-homomorphisms $j_i$ from $B$ satisfying
\[
 j_i(a)=a,\qquad \frac1N\sum_i j_i(x)=E(x)
\]
for any $a\in A$ and $x\in B$.
\end{proposition}
\begin{proof}
Applying the presentation to the tensor powers of $X$, made strict, and taking sums and subobjects gives a unitary tensor functor \cite{generic,fuss}
\[
 F:Rep(S_N^+)\to Corr(A),\qquad F(D,m_D,\eta_D)=(X,m,\eta).
\]
For $N=2,3$ one must divide out the null space of the diagram trace. Indeed, closing $T^*T$ gives the same scalar in both realizations. In either one this scalar vanishes only when the image of $T$ vanishes, by the conjugate equations. Thus the functor passes to the quotient in these cases too.

Theorem 2.2 of Neshveyev \cite{nes} realizes $F$ as the spectral functor of an action of the reduced compact quantum group on a unital $C^*$-algebra $P_0$, with $P_0^G=A$. The action is free by Baum, De Commer and Hajac \cite{bdh}, since the tensor maps are unitary. In particular
\[
 X\simeq(D\otimes P_0)^G,\qquad \langle x,y\rangle_A=\frac1N\sum_i y_i^*x_i
\]
on the right, since $(\sqrt N e_i)_i$ is orthonormal. The tensor maps multiply coefficients in their given order. Thus $F(m_D)$ and $F(\eta_D)$ identify the product and unit on $B$ with the pointwise product and unit on the right. The involution is preserved as well, since on both sides left multiplication by $x$ has adjoint left multiplication by $x^*$. Writing the isomorphism as $x\to(j_i(x))$, we obtain the first formula in the statement from $\eta$ and the second from $\eta^*=E$.
\end{proof}

Take the full free product $Q$ of $N$ copies of $B$ amalgamated over $A$, modulo $\sum_i j_i(x)=NE(x)$. We use Proposition \ref{exist} only to ensure that $A$ embeds in $Q$. With $C(G)$ the full $C^*$-algebra of $G=S_N^+$, we have an action $\alpha:Q\to C(G)\otimes Q$ given by
\[
 \alpha(j_i(x))=\sum_j u_{ij}\otimes j_j(x).
\]
Indeed the row relations give multiplicativity and the column sums preserve the average. Coassociativity follows from the coproduct formula, and density from the fact that words of length $k$ transform according to $u^{\otimes k}$.

We claim that $Q^G=A$. Indeed, let $h$ be the Haar state of $G$ and put $\Phi=(h\otimes id)\alpha$. For a word of length $k$ we have
\[
 \Phi(j_{i_1}(x_1)\ldots j_{i_k}(x_k))
 =\sum_{j_1,\ldots,j_k}h(u_{i_1j_1}\ldots u_{i_kj_k})j_{j_1}(x_1)\ldots j_{j_k}(x_k).
\]
The matrix of Haar integrals is the orthogonal projection onto $Fix(u^{\otimes k})$. Its rows are linear combinations of the vectors $\delta_\pi(j)$, $\pi\in NC(k)$, imposing equal indices within each block, by \cite{generic,lib}. For an interval block $[p,q]$ the sum over its index gives
\[
 \sum_a j_a(x_p)\ldots j_a(x_q)=NE(x_p\ldots x_q).
\]
This belongs to $A$ and can be absorbed into the neighboring factor. Removing interval blocks successively proves that $\Phi(Q)=A$.

\begin{proposition}\label{trace}
The state $\tau=\tau_A\circ\Phi$ is a trace on $Q$.
\end{proposition}
\begin{proof}
By transitivity and averaging we have $\tau j_i=\tau_B$. Now fix $x,y\in B$. By invariance, the matrix with entries $\tau(j_i(x)j_l(y))$ is fixed by $u^{\otimes2}$, so it is constant off the diagonal. Summing over both indices gives
\[
 \tau(j_i(x)j_l(y))=
 \begin{cases}
 \tau_B(xy)&i=l,\\[3pt]
 \displaystyle\frac{N\tau_A(E(x)E(y))-\tau_B(xy)}{N-1}&i\ne l.
 \end{cases}
\]
This is symmetric in the 2 entries. To identify the spectral space of $u$, put $V_{ia}=N^{-1/2}j_i(b_a)$. The 2 basis identities give
\[
 (V^*V)_{ab}=E(b_a^*b_b)=\delta_{ab},\qquad
 (VV^*)_{ii}=\frac1N j_i\Big(\sum_a b_ab_a^*\Big)=1.
\]
Thus the projection $1-VV^*$ has zero diagonal and vanishes. Since $(id\otimes\alpha)V=u_{12}V_{13}$, any covariant column $Y$ for $u$ has $V^*Y\in A^N$. Thus $Y=V(V^*Y)$ is of the form $(j_i(y))_i$ for some $y\in B$.

Against the coefficients of any irreducible representation outside $u$, both orders of the product with $j_i(x)$ have zero expectation by invariance and $u\simeq\bar u$. The preceding computation therefore puts each $j_i(x)$ in the centralizer of $\tau$, by density of the spectral subalgebra. This proves the assertion.
\end{proof}

We now pass to the von Neumann algebra generated by the $N$ copies of $B$.

\begin{proof}[Proof of Theorem A, first part]
Set $P=\pi_\tau(Q)''$. The map $a\otimes x\to\alpha(x)(a\otimes1)$ on $L^2(G)\otimes L^2(Q,\tau)$ is isometric by invariance of $\tau$ and onto by the density condition. Thus $\alpha$ extends normally to $P$ by conjugation by this unitary. The restriction of $\pi_\tau$ to $A$ is faithful and normal, since $\tau(w^*aw)=\tau_A(a\Phi(ww^*))$ for $w\in Q$ and $a\in A$. Thus $P^G=A$ by normality of Haar averaging.

For the unitary $V$ above, every covariant column in $P$ is still $Vc$ with $c\in A^N$. Thus $x\to(j_i(x))$ identifies $B$ with $(D\otimes P)^G$, with the $j_i$ trace preserving embeddings.

For tensor powers of $u$ we have unitary eigenmatrices $W$ obtained by taking ordered products of copies of $V$ on different matrix legs. For a summand with isometric inclusion $s$ put $p=ss^*$. Then $W^*pW$ lies in a matrix algebra over $A$ and has the same trace as $p$. As $A$ is a factor, we can write
\[
 W^*pW=qq^*,\qquad q^*q=1
\]
with $q$ a rectangular matrix over $A$ having as many columns as $s$. Now $s^*Wq$ is a unitary eigenmatrix for the summand. This gives semiduality since $u$ generates $Rep(G)$. It gives faithfulness too, by recovering the coefficients of each representation from its eigenmatrix.

In any realization, the coordinate maps $j_i$ agree on $A$. Their average belongs to $A$ by the column sums, and is $E$ since $\tau_P j_i=\tau_B$ by uniqueness of the trace on $B$. We obtain an equivariant morphism from $Q$, preserving the trace by Haar averaging. Its image generates $P$, since for each tensor power $W$ has entries in the image and every covariant column $Y$ is $W(W^*Y)$ with $W^*Y$ over $A$. The entries of these columns span a weakly dense subalgebra by Peter--Weyl theory. Uniqueness follows by GNS.
\end{proof}

\section{The center}

As in \cite{push}, let $W_k\subset(\mathbb C^N)^{\otimes k}$ consist of the tensors which vanish on neighboring equal indices, and sum up to $0$ over each index with the other ones fixed. Here $W_0=\mathbb C$, and we use the standard orthonormal basis $e_1,\ldots,e_N$ of $\mathbb C^N$. Denote by $\Pi_k$ the orthogonal projection onto $W_k$.

For $N\geq4$ the $W_k$ carry the irreducible representations $u^{(k)}$ of $S_N^+$. Indeed $W_k$ is the joint kernel of the adjacent multiplications and the single deletions, which are intertwiners. A noncrossing partition from $k$ points to $l\leq k$ points, other than the identity, has an upper singleton or 2 neighboring upper points in the same block, by looking at an innermost interval. Thus its map vanishes on $W_k$, see \cite{lib,push}. This gives irreducibility and inequivalence, by the noncrossing partition description of the intertwiners. The orthogonal complement of $W_k$ is a sum of images of adjoints of the kernel maps, and so has lower degree. Finally $W_k\ne0$, by alternating $e_1-e_2$ and $e_3-e_4$ in a tensor product.

For $S\subset\{1,\ldots,N\}$ write $W_k(S)$ for the subspace supported on words whose first letter belongs to $S$.

\begin{lemma}\label{span}
For $N\geq5$ and $k\geq1$ the space $W_k(S)$ is spanned by the tensors
\[
 (e_{a_1}-e_{b_1})\otimes\ldots\otimes(e_{a_k}-e_{b_k})
\]
with $\{a_1,b_1\}\subset S$ and with consecutive pairs disjoint.
\end{lemma}
\begin{proof}
These tensors belong to $W_k(S)$. For the converse we proceed by recurrence on $k$, the result being clear at $k=1$. Write $\widehat i$ for the alphabet with $i$ removed. By taking slices in the first leg we have to study the relations
\[
 \sum_{i\in S}y_i=0,\qquad y_i\in V_i=W_{k-1}(\widehat i).
\]
We claim that for any 3 distinct letters $i,j,l$ we have
\[
 V_i=(V_i\cap V_j)+(V_i\cap V_l).
\]
Indeed choose 2 distinct letters $a,b$ outside $\{i,j,l\}$. By recurrence we have
\[
 W_{k-2}=W_{k-2}(\widehat a)+W_{k-2}(\widehat b),
\]
with both terms equal to $\mathbb C$ in degree 0. To see this, the only first pair needing attention is $\{a,b\}$. Write $e_a-e_b=(e_a-e_c)+(e_c-e_b)$ with $c$ outside this pair and the next one, possible since $N\geq5$.

Given $y\in V_i$, write the negative of its $j$-slice as $z_a+z_b$ according to this decomposition. Make a vector $y'$ by keeping the $j$-slice of $y$, putting $z_a,z_b$ at $a,b$, and zero elsewhere. Its slices sum up to zero and each avoids its own letter. Thus $y'\in V_i\cap V_l$ and $y-y'\in V_i\cap V_j$, as claimed.

When $|S|\geq3$ choose $i,j,l\in S$ distinct and write $y_i=v+w$ according to the claim. Subtract
\[
 (e_i-e_j)\otimes v+(e_i-e_l)\otimes w
\]
from the original tensor. This eliminates the $i$-slice. Continuing we are left with at most 2 slices, hence again with a pair relation. Each such term $(e_i-e_j)\otimes v$ has $v\in W_{k-1}(\widehat i\cap\widehat j)$, and recurrence gives the result.
\end{proof}

At $N=4$ the spanning result fails already for $k=3$. The middle pair determines the 2 outside pairs, up to order, so the span has dimension at most $6$, whereas $\dim W_3=7$ by the fusion rules in \cite{generic}.

Let $L_k\subset L^2(G,h)$ be the coefficient space of $u^{(k)}$, with projection $p_k$. Since the Haar state is a trace we have bounded operators
\[
 T_{ij}\xi=\sum_r u_{ri}\xi u_{rj}
\]
on $L^2(G,h)$. Each $T_{ij}$ is an orthogonal projection, by column orthogonality and commutation of left and right multiplication. By the row sums we have $\sum_{ij}T_{ij}=N\,id$.

\begin{lemma}\label{raise}
For $N\geq5$ and $k\geq1$ the map
\[
 L_k\to\bigoplus_{i,j}L_{k+2},\qquad
 \xi\to(p_{k+2}T_{ij}\xi)_{ij}
\]
is injective.
\end{lemma}
\begin{proof}
Identify $L_k$ with $\overline{W_k}\otimes W_k$ by matrix coefficients. Multiplication on the left by $u_{ri}$ and on the right by $u_{rj}$ gives coefficients of $u\otimes u^{(k)}\otimes u$. Its unique summand of degree $k+2$ is $W_{k+2}$, since $W_{k+2}\subset\mathbb C^N\otimes W_k\otimes\mathbb C^N$. Thus our map is $\bar R\otimes S$, up to reordering the legs, where
\[
 Rv=\Pi_{k+2}\sum_r e_r\otimes v\otimes e_r,\qquad
 Sw=\big(\Pi_{k+2}(e_i\otimes w\otimes e_j)\big)_{ij}.
\]
Take a spanning tensor $t$ of Lemma \ref{span}. Choose $r$ outside the first and last pairs of $t$, and $s,l$ different from $r$ outside the first and last pair respectively. Then
\[
 t'=(e_r-e_s)\otimes t\otimes(e_r-e_l)\in W_{k+2}.
\]
Writing $S_{ij}$ for the components of $S$, we obtain
\[
 R^*t'=(1+\delta_{sl})t,\qquad S_{rr}^*t'=t.
\]
Indeed for $R^*$ we contract the 2 outside legs against $\sum_i e_i\otimes e_i$, while for $S_{rr}^*$ we contract them against $e_r\otimes e_r$. Thus both maps are injective.
\end{proof}

We will apply Lemma \ref{raise} to the eigenspaces of a compact operator. For the use of conjugation operators in the study of factoriality, see Vaes and Vergnioux \cite{vv} and Brannan \cite{br}.

\begin{proposition}\label{compact}
Let $N\geq5$. If a positive compact operator $K$ on $L^2(G)$ preserves each $L_k$ and satisfies
\[
 \sum_{ij}T_{ij}KT_{ij}=NK,
\]
then $K$ vanishes on the orthogonal complement of the constants.
\end{proposition}
\begin{proof}
Since $T_{ij}1=\delta_{ij}1$, we can restrict this identity to $L^2(G)\ominus\mathbb C1$. If the restriction of $K$ is nonzero, let $\lambda>0$ be its largest eigenvalue. For every vector $\xi$ in the corresponding eigenspace we have, on this complement,
\[
 \sum_{ij}\|(\lambda-K)^{1/2}T_{ij}\xi\|_2^2=0
\]
because $\sum_{ij}T_{ij}^2=N\,id$. Thus the eigenspace is invariant under all $T_{ij}$. It is finite dimensional and graded, so has a last nonzero component, say in $L_k$ with $k\geq1$. For a nonzero vector $\xi$ in this component we must have $p_{k+2}T_{ij}\xi=0$ for all $i,j$, contradicting Lemma \ref{raise}.
\end{proof}

In a group von Neumann algebra the Fourier coefficients of a central element are constant on conjugacy classes. The operator $K$ in the next proof plays the role of the squared moduli of these coefficients.

\begin{proof}[Proof of Theorem B]
Let $z\in Z(P)$, put $Z=\alpha(z)$ and consider the slices
\[
 z_\xi=(h(\xi^*\,\cdot\,)\otimes id)Z,\qquad \xi\in L^2(G).
\]
The positive operator $K$ with quadratic form $\langle K\xi,\xi\rangle=\|z_\xi\|_2^2$ is trace class, with $Tr(K)=\|z\|_2^2$ by Parseval. It is block diagonal with respect to the $L_k$. Indeed $(id\otimes\alpha)Z=(\Delta\otimes id)Z$ and $\Delta(L_k)\subset L_k\otimes L_k$ imply that $z_\xi$ lies in the spectral subspace of $u^{(k)}$ for $\xi\in L_k$. Distinct such subspaces are orthogonal by invariance of the trace.

Let $V$ be the eigenmatrix in the statement. Since $z$ commutes with its entries, $Z$ commutes with $uV$, suppressing the tensor legs. Thus
\[
 u^*Zu=VZV^*.
\]
As $h$ is a trace, we have $h(\xi^*u_{ri}a u_{rj})=h((u_{ri}\xi u_{rj})^*a)$. Thus slicing the $(i,j)$ entry by $h(\xi^*\,\cdot\,)$ on the quantum group leg gives
\[
 z_{T_{ij}\xi}=\big[V(1\otimes z_\xi)V^*\big]_{ij}.
\]
Taking squared $2$-norms and summing gives
\[
 \sum_{ij}\|z_{T_{ij}\xi}\|_2^2=N\|z_\xi\|_2^2,\qquad
 \sum_{ij}T_{ij}KT_{ij}=NK.
\]
Proposition \ref{compact} gives $z_\xi=0$ for $\xi\perp1$, hence $Z=1\otimes z_1$. By coassociativity $z_1$ is fixed, and by injectivity $z=z_1$. Thus $Z(P)\subset P^G$ and hence $Z(P)\subset Z(P^G)$.
\end{proof}

\begin{proof}[End of the proof of Theorem A]
We have $P^G=A$ and the eigenmatrix $V$ constructed in Proposition \ref{trace}. Thus for $N\geq5$ Theorem B shows that $P$ is a factor. It is of type ${\rm II_1}$ since it is finite and contains $A$.
\end{proof}

For the regular action the fixed point algebra reduces to the scalars.

\begin{corollary}
For $N\geq5$ the von Neumann algebra $L^\infty(S_N^+)$ is a ${\rm II_1}$-factor.
\end{corollary}
\begin{proof}
Apply Theorem B to the coproduct, with $V=u$. The Haar state is a trace and the spaces $L_k$ give infinite dimension.
\end{proof}

\section{The standard invariant}

We go back to the fixed point construction, with $G=S_N^+$ and $D=\mathbb C^N$. Let $\mathbb C=D_0\subset D_1=D\subset D_2\subset\ldots$ be the Jones tower for the uniform trace. Thus
\[
 D_{2r}=M_N(\mathbb C)^{\otimes r},\qquad D_{2r+1}=M_N(\mathbb C)^{\otimes r}\otimes D
\]
with $D$ embedded diagonally in $M_N(\mathbb C)$. The right actions $\beta_k$ on the even terms are conjugation by $u^{\otimes r}$, and on the odd terms they are restrictions from the next even term. For a left action $\alpha$ on $P$ we write
\[
 (D_k\otimes P)^G=\{X\in D_k\otimes P\mid(\beta_k\otimes id)X=(id\otimes\alpha)X\}.
\]
In particular $\beta_1(e_j)=\sum_i e_i\otimes u_{ij}$, as in the introduction. As a representation $D_k$ is equivalent to $u^{\otimes k}$. Indeed the matrix legs give $u^{\otimes r}$ and its conjugate, with the dual legs in reverse order, and the extra diagonal leg at odd levels contributes a copy of $u$. Here we use $\bar u=u$.

\begin{proposition}\label{tower}
Let $G$ act semidually on $P$, with $A=P^G$ and $B=(D\otimes P)^G$ both ${\rm II_1}$-factors. Then $[B:A]=N$ and the Jones tower $A=A_0\subset A_1=B\subset A_2\subset\ldots$ is given by
\[
 A_k=(D_k\otimes P)^G,\qquad A'\cap A_k=(D_k\otimes C)^G
\]
where $C=A'\cap P$, with the restriction of the action on $P$.
\end{proposition}
\begin{proof}
Let $V$ be a unitary eigenmatrix for $u$. The expectation onto $A$ is coordinate averaging, so the columns of $\sqrt N V$ are orthonormal over $A$. They span $B$ as a right $A$-module since $V^*Y\in A^N$ for $Y\in B$. Thus $[B:A]=N$.

We use the tower argument in Theorem 5.1 of \cite{fixed}, whose Lemma 4.1 only requires semiduality. See also De Commer and Yamashita \cite{dy} for related finite index inclusions of $C^*$-algebras. The traces and expectations on the $D_k$ are equivariant, and the Jones projections are fixed. Indeed the first 2 projections are the all-one matrix divided by $N$ and $\sum_i e_{ii}\otimes e_i$, and the others are obtained by tensoring on the left by identities.

The equivariant map $D_k\otimes D_k\to D_{k+1}$ given by $x\otimes y\to xf_ky$, with $f_k$ the Jones projection, is onto and has an equivariant linear right inverse. The spectral space of a tensor product is spanned by products of the spectral columns of the 2 representations. Indeed the ordered product of 2 unitary eigenmatrices is a unitary eigenmatrix for the tensor product, and its columns span over $A$. Applying this to the right inverse shows that each successive algebra is spanned by $Xf_kY$, with $X,Y$ in the preceding algebra, writing $f_k$ for $f_k\otimes1$.

The expectations restrict, so we have the basic construction relations and the expectation of $Xf_kY$ onto the preceding algebra is $XY/N$. With the faithful product traces this identifies the successive basic constructions by Jones \cite{jones}. Finally $A$ sits as $1\otimes A$ throughout and $\alpha(C)\subset L^\infty(G)\,\overline\otimes\,C$ since $A$ is fixed. This proves the second formula.
\end{proof}

For the other row write $x\in B$ as $(j_i(x))_i$, and choose a right orthonormal basis $b_1,\ldots,b_N$ as before. We use the following maps on $C$.

\begin{proposition}\label{second}
The maps
\[
 \Theta_{ij}(c)=\frac1N\sum_a j_i(b_a)cj_j(b_a)^*
\]
are basis independent idempotents on $C$. For $k\geq2$, writing $D_k=M_N(\mathbb C)\otimes D_{k-2}$, we have
\[
 B'\cap A_k=\{Z\in(D_k\otimes C)^G\mid (id\otimes\Theta_{ij})Z_{ij}=Z_{ij}\ \forall i,j\}
\]
where $Z_{ij}\in D_{k-2}\otimes C$ are the matrix entries of $Z$.
\end{proposition}
\begin{proof}
For $c\in C$ the map $s\otimes_A t\to j_i(s)cj_j(t)$ is balanced. Apply it to
\[
 \sum_a xb_a\otimes_A b_a^*=m^*(x)=\sum_a b_a\otimes_A b_a^*x.
\]
At $x=1$ we get basis independence, and in general we obtain
$j_i(x)\Theta_{ij}(c)=\Theta_{ij}(c)j_j(x)$. In particular the image lies in $C$, by taking $x\in A$. Conversely the map fixes each such intertwiner, since $\sum_a b_ab_a^*=N$. The result follows by commuting with the diagonal copy of $B$.
\end{proof}

Observe that the matrix of the $\Theta_{ij}$ is simply
\[
 (\Theta_{ij}(c))_{ij}=V(1\otimes c)V^*
\]
with $V$ the eigenmatrix in Proposition \ref{trace}. Thus the traced algebra $C$, its action and these maps give both rows, with their inclusions, traces and Jones projections.

\begin{proof}[Proof of Theorem C]
Any action of $G$ on a ${\rm II_1}$-factor $P$ preserves its trace $\tau$. Indeed $(h\otimes\tau)\alpha$ is a normal tracial state, hence equals $\tau$, and is invariant by Haar averaging.

A minimal action is semidual by Theorem 7.1 of \cite{fixed}. Since $A'\cap P=\mathbb C$, the fixed point algebra $A$ is a ${\rm II_1}$-factor. Also $A'\cap B=D^G=\mathbb C$ by transitivity, so $B$ is a factor. Proposition \ref{tower} applies.

For $N\geq4$ we have
\[
 \dim D_k^G=\dim Fix(u^{\otimes k})=\frac1{k+1}\binom{2k}{k}
\]
by \cite{generic}. This is the dimension of the Temperley--Lieb algebra generated by the Jones projections in $A'\cap A_k$. When $C=\mathbb C$ we have equality with this algebra at every level, giving the $A_\infty$ standard invariant.

Conversely, reconstruct the action of Theorem A for an $A_\infty$ subfactor. We have $D_k^G\otimes1\subset(D_k\otimes C)^G$ with equality of dimensions at every level. Since $C^G=\mathbb C$, if $C\ne\mathbb C$ it contains a nontrivial irreducible spectral subspace. This contributes extra vectors to $(D_k\otimes C)^G$ for some $k$, since every irreducible occurs in some $u^{\otimes k}$. Thus $C=\mathbb C$, which implies factoriality of $P$ even at $N=4$. Uniqueness in Theorem A completes the proof.
\end{proof}

Since hyperfiniteness passes both ways at finite index, the existence question in \cite{cgt}, part 1, for $S_N^+$ is equivalent to the existence of an $A_\infty$ subfactor of the hyperfinite ${\rm II_1}$-factor $R$ of index $N$, as constructed in \cite{cl}.

\section{Examples}

Take $\Gamma=\mathbb Z_N$ in the example of the introduction. At $N=2$ the action of $S_2^+=S_2$ is regular, so evaluation at the first coordinate gives $B\simeq P$. For $N\geq3$ the passage to $S_N^+$ changes the algebra carrying the action.

\begin{proposition}
At $N=3,4$ the algebra $P$ of Theorem A can have nontrivial center, even for an irreducible subfactor.
\end{proposition}
\begin{proof}
Let $H=\mathbb Z_N\subset S_N$ act regularly on the $N$ points and outerly on a ${\rm II_1}$-factor $R$ by $\gamma$. Write $\rho_g$ for right translation by $g\in H$ on $L^\infty(G)$, and put
\[
 P=(L^\infty(G)\,\overline\otimes\,R)^{\rho_g\otimes\gamma_g,\ g\in H}.
\]
Left comultiplication gives an action with $P^G=R^H$. A covariant column in $L^\infty(G)\,\overline\otimes\,R$ has the form $X_i=\sum_j u_{ij}\otimes x_j$, with $x_j\in R$, by multiplying by $u^*$. Since $\rho_g(u_{ij})=u_{i,gj}$, its entries belong to $P$ precisely when $x_{gj}=\gamma_g(x_j)$. Thus evaluation of $(x_j)$ at the first point identifies the inclusion with $R^H\subset R$. This is an irreducible subfactor of index $N$, so by uniqueness this $P$ is the algebra of Theorem A.

For $N=3$ the 2 right cosets give central projections in $P$. For $N=4$ the Pauli model \cite{pauli} embeds $L^\infty(S_4^+)$ into $M_4(L^\infty(SU_2))$ by the Haar integral formula. Thus it is subhomogeneous and infinite dimensional, so its center is infinite dimensional. The fixed part of this center under the finite group $H$ is still infinite dimensional and lies in $Z(P)$.
\end{proof}

The same construction works for any $N\geq5$, and now $P$ is a factor. The action is nonminimal, since the first higher relative commutant of $R^H\subset R$ has dimension $N$, whereas for an $A_\infty$ subfactor it has dimension 2. More explicitly, irreducibility of $R^H\subset R$ gives
\[
 (R^H)'\cap P=L^\infty(G)^H\otimes1
\]
where the fixed points on the right are taken under right translation.

If we allow a larger compact quantum group, we can always have an action on a factor. Indeed replace $G,P$ in Theorem A by
\[
 \widetilde G=G*\widehat{F_N},\qquad
 \widetilde P=P*_A\big(A\,\overline\otimes\,L(F_N)\big)
\]
with tracial amalgamation. Use the given action on $P$ and the coproduct on the group factor. They agree on $A$, and the coefficients of a centered letter are centered over $A$, by equivariance of the expectations. Thus the action on the algebraic free product preserves the free product trace, by considering alternating centered words, and extends normally in the trace representation.

By the free product rule of Wang \cite{free}, alternating products of nontrivial irreducible representations are irreducible. Thus no reduced word involving the new letters contributes to the fixed points or to the spectral space of $u$. This leaves the inclusion unchanged.

Finally conjugating by group unitaries tending to infinity sends reduced words containing a centered $P$-letter weakly to zero, by freeness, as in Ioana, Peterson and Popa \cite{ipp}. Hence a central element lies in $A\,\overline\otimes\,L(F_N)$ and is scalar. Here the action of $\widetilde G$ on the $N$ points alone is no longer faithful.

\end{document}